\documentclass[11pt]{article}
\usepackage[margin=.94in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz,graphicx,xcolor,microtype}
\usepackage[colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!48!black,citecolor=blue!45!black]{hyperref}
\definecolor{inkblue}{RGB}{35,84,121}
\definecolor{inkorange}{RGB}{154,69,28}

\allowdisplaybreaks
\title{\bfseries Two questions of Cs\'oka, Hubai and Lov\'asz on locally common graphs}
\author{Research draft for verification}
\date{23 November 2026}
\begin{document}\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000051}{\underline{Proofs and People project P000051}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}Global commonness, cut-norm local commonness, and uniform-norm local commonness form a strict hierarchy. A wheel on a pentagon together with sufficiently many disjoint squares is cut-locally common and globally uncommon. There is also an explicit connected example on 24 vertices. For $k$ paws and $\ell$ disjoint squares with $\ell>0$ every ratio passes the uniform local test, whereas the cut-local inequality holds exactly for $k/\ell<20+12\sqrt3$. These give affirmative answers to the two norm-separation questions of Csóka, Hubai and Lovász. We also analyze other odd-cycle lengths and equality cases.\end{abstract}
For bounded kernels the cut norm is at most the uniform norm. Hence a neighbourhood in the cut norm tests more perturbations. The two questions in Section 5 of Cs\'oka, Hubai and Lov\'asz \cite{CHL} ask whether both implications are strict. We first prove the separations, then derive the more general cycle criteria. A perturbation with large pointwise values can remain small in cut norm; a signed incidence construction makes this difference visible in one additional paw. Weak local commonness allows a different radius in every fixed direction. A classification of that property remains open here.

The distinction between local and weak local commonness and the expansion by even edge sets come from \cite{CHL}. The analysis of small even edge decks by Hancock, Kr\'al', Krnc and Volec is closely related \cite{HKKV}. Four-cycle forcing follows Chung, Graham and Wilson \cite{CGW}. The five-wheel was proved globally common by Hatami and collaborators \cite{Wheel}; taking its union with squares here has a different extremal effect. Conditional densities at a root are used in graph limits and flag algebras \cite{Lovasz,Flag}. The relevant covariance inequality and witness calculations are derived below.
For a finite graph $F$ and a bounded symmetric kernel $X$ on $[0,1]^2$, write
\[
 t(F,X)=\int_{[0,1]^{V(F)}}\prod_{uv\in E(F)}X(x_u,x_v)\,\prod_{u\in V(F)}dx_u.
\]
For a graphon $0\le W\le1$, its two colours are $W$ and $1-W$. The minimum over $W$ of the sum of the two colour densities is $c(F)$, the Ramsey multiplicity constant. The random benchmark is $2^{1-e(F)}$, and $F$ is common when the minimum equals this value. Equivalently, with $U=2W-1$ the normalized objective $M_F(U)=(t(F,1+U)+t(F,1-U))/2$ is at least one for every $|U|\le1$. Cut compactness and continuity of fixed graph densities are used in the form in \cite{Lovasz}.
\tableofcontents\medskip
\section{Two local notions of commonness}
\subsection*{A signed counting estimate}

Let $U=2W-1$, let $T$ be its integral operator, and put
\[
 \mu=t(K_2,U),\qquad \tau=t(K_3,U),\qquad
 D=\|T\mathbf1\|_2^2,\qquad Q=\operatorname{Tr}(T^4),\qquad E=D+Q.
\]
We have $\mu^2\le D$ and $\tau^2\le Q$, the latter by
Cauchy--Schwarz on the eigenvalues and $\operatorname{Tr}(T^2)\le1$.
For a $K_4$-free graph $H$ with $m$ edges and $b$ triangles we claim that
\begin{equation}
 t(H,1\pm U)=1\pm(m\mu+b\tau)+O_H(E).
 \label{eq:probe-core-expansion}
\end{equation}
To see this, expand over the edge subsets of $H$. Suppose a connected
graph $F$ in this expansion contains a chordless cycle of length $j\ge4$.
Fix the variables outside the cycle. Apart from a scalar of absolute
value at most one, the remaining integral has the form
$\operatorname{Tr}(TM_1\cdots TM_j)$, where each $M_i$ is multiplication
by a function bounded by one in absolute value. The Schatten H\"older
inequality bounds this trace in absolute value by $\|T\|_{S_4}^4=Q$.
Use the Schatten $4$-norm for four instances of $T$ and operator norm
at most one for all other factors.

If $F$ is chordal and is neither a clique nor a single vertex, it has two
nonadjacent simplicial vertices, by Dirac's characterization of chordal
graphs~\cite{Dirac}. Each has degree one or two since $F$ is $K_4$-free. Integrate
out these two vertices first. Each produces either $T\mathbf1(x)$ or
the kernel of $T^2$ at $(x,y)$. The $L^2$ norms of these factors are
$\sqrt D$ and $\sqrt Q$, respectively. Cauchy--Schwarz bounds the
integral by $E$, including when the two neighbour sets intersect.
This deals with every connected edge-containing $F$ except $K_2$ and
$K_3$. If an edge subset consists of two or more nontrivial components,
either one component already costs $O(E)$, or two components contribute
factors from $\{\mu,\tau\}$, whose product is $O(E)$. All remaining
factors have absolute value at most one. This proves
\eqref{eq:probe-core-expansion}.

\label{sec:local-topologies}

For a symmetric kernel $U$ with $|U|\le1$, write
\[
 M_H(U)=\tfrac12\bigl(t(H,1+U)+t(H,1-U)\bigr).
\]
Thus $H$ is locally common in a norm if $M_H(U)\ge1$ throughout
some ball about $0$ in that norm, among kernels with $|U|\le1$.
Cs\'oka, Hubai and Lov\'asz asked whether a globally uncommon graph
can be locally common in the cut norm, and whether local commonness
in $L^\infty$ can differ from local commonness in the cut norm
\cite[Section~5]{CHL}. Both possibilities occur.

\paragraph{Uniform perturbations.}
Every $K_4$-free graph containing a $C_4$ is locally common in
$L^\infty$. To see this, put $d=t(P_2,U)$, where $P_2$ is the
two-edge path, and $q=t(C_4,U)$. Set $\epsilon=\|U\|_\infty\le1$.
Expand $M_H(U)$ over even cardinality edge subsets of $H$.
The two-edge terms contribute at least $d$, since $H$ has an
adjacent edge pair and every disjoint pair contributes $(\int U)^2$.
Each four-cycle contributes $q$. A four-edge forest contributes
in absolute value at most $\epsilon^2d$, by integrating two leaves
(a separate single-edge component can instead be integrated in full).
The other four-edge possibilities consist of a triangle with either
a pendant edge or a disjoint edge. Write $D(x)=\int U(x,y)\,dy$
and $R(x)=\int U(x,y)U(y,z)U(z,x)\,dy\,dz$. By Cauchy--Schwarz,
\[
 \|R\|_2^2\le \epsilon^2\int (U^2)(x,y)^2\,dx\,dy
 =\epsilon^2 q,
\]
where $U^2$ denotes operator composition. These terms are at most
$\epsilon\sqrt{dq}$ in absolute value.
Finally, the signed domination estimate for $K_4$-free graphs proved above,
applied to $U/\epsilon$, bounds every term with $j\ge6$ edges by
$\epsilon^{j-2}d+\epsilon^{j-4}q$ in absolute value.
The case $\epsilon=0$ is immediate. Consequently
\[
 M_H(U)\ge1+d+q-O_H(\epsilon)(d+q),
\]
which proves the assertion.

\paragraph{A cut-local graph that is globally uncommon.}
In fact, for every $K_4$-free graph $F$, the graph
$F\sqcup kC_4$ is locally common in the cut norm for all sufficiently
large $k$. Here are the local details. Let $\eta=d+q$, and write
$h_\pm=t(F,1\pm U)=1+E\pm B$. The signed domination estimate
gives $|E|\le C_F\eta$ and $|B|\le C_F\sqrt\eta$ near zero:
the two exceptional odd terms are the edge and the triangle,
whose absolute densities are at most $\sqrt d$ and $\sqrt q$,
respectively. Also write
\[
 t(C_4,1\pm U)=1+D\pm L,\qquad
 D=4d+2(\textstyle\int U)^2+q,\quad
 L=4\textstyle\int U+4t(P_3,U),
\]
where $P_3$ is the three-edge path. We have $D\ge\eta$,
$D=O(\eta)$ and $L=O(\sqrt\eta)$ since
$|t(P_3,U)|=|\langle D_U,U D_U\rangle|\le d$ for $D_U(x)=\int U(x,y)\,dy$.
For each fixed $k\ge2$, averaging $h_\pm(1+D\pm L)^k$ gives
\[
 1+E+kD+kBL+\binom{k}{2}L^2+o_{F,k}(\eta).
\]
Completing the square in $L$ bounds the last two displayed polynomial
terms below by $-kB^2/(2(k-1))\ge-C_F^2\eta$. Take
$k>C_F+C_F^2+1$. Cut convergence of $U$ to zero implies
$\eta\to0$ by the counting lemma for bounded kernels, proving cut-local
commonness.

For a concrete example take $F$ to be the graph formed by adjoining
a universal vertex to $C_5$. It is $K_4$-free and four-chromatic.
In the balanced complete tripartite red graphon there is no red $F$.
Its blue complement has normalized $C_4$ density $16/27$.
Thus the normalized monochromatic density of $F\sqcup kC_4$ tends
to zero in this colouring as $k\to\infty$. For all sufficiently large
$k$ the graph is globally uncommon and locally common in the cut norm.

\paragraph{An exact transition for paws and four-cycles.}
Let $P$ be the paw (a triangle with one pendant edge). For integers
$k\ge0$ and $l\ge1$, the graph $H=kP\sqcup lC_4$ is locally
common in $L^\infty$. It is locally common in the cut norm exactly when
\[
                          k/l<20+12\sqrt3.
\]
In particular, $40P\sqcup C_4$ is locally common in the cut norm,
and $41P\sqcup C_4$ is not.

The $L^\infty$ assertion follows from the uniform-perturbation
result above. To prove the positive direction for the cut norm, let
$a=\int U$ and $\tau=t(C_3,U)=\int R$, with $D_U$, $R$, $d$, $q$
as above. Put $v=d-a^2$ and $w=q-\tau^2$. We claim that
\[
                  \tau^2+2\operatorname{Var}(R)\le q.
\]
Indeed, for every real $f\in L^2$, symmetry and Cauchy--Schwarz give
\[
 \left(\int fR\right)^2
 =\left(\int \tfrac{f(x)+f(y)}{2}U(x,y)(U^2)(x,y)\,dx\,dy\right)^2
 \le \frac q2\left(\|f\|_2^2+(\textstyle\int f)^2\right).
\]
Here $|U|\le1$. Substitution of $f=\tau+2(R-\tau)$ proves the claim.
In particular $w\ge0$ and
$|\operatorname{Cov}(D_U,R)|\le\sqrt{vw/2}$.

The even-degree part of $t(P,1\pm U)$ in the sign $\pm$ is
$1+5d+a^2+\int D_UR$. Its odd part is
$\pm(4a+\tau+O(d))$, since the remaining three-edge terms are a
three-edge star and two three-edge paths; their absolute densities
are at most $d$. The corresponding even and odd parts for $C_4$ are
$1+4d+2a^2+q$ and $\pm(4a+O(d))$.
Multiplying over components and averaging the two signs therefore yields,
with $m=4(k+l)$ and $A=5k+4l$,
\begin{align*}
 M_H(U)-1={}& Av+lw+k\operatorname{Cov}(D_U,R)\\
 &+\binom{m}{2}a^2+k(m-3)a\tau+
                  \left(l+\binom{k}{2}\right)\tau^2
                  +o_{k,l}(d+q).
\end{align*}
For instance, each term containing a triangle and one scalar edge
has $m-3$ possible choices of this edge. The expansion also follows
directly by collecting the quadratic products of the displayed odd
parts. Since $|a|+|\tau|=O(\sqrt{d+q})$, each discarded product
is $O_{k,l}((d+q)^{3/2})$.

The quadratic form in $a,\tau$ is positive definite: four times its
determinant is
\[
  4k^3+(20l-5)k^2+(48l^2-4l)k+32l^3-8l^2>0.
\]
The first line is at least $Av+lw-k\sqrt{vw/2}$.
If $k^2<8lA$, this is at least a positive constant times $v+w$,
by positive definiteness in $\sqrt v,\sqrt w$. Since
$a^2+\tau^2+v+w=d+q$, the error is absorbed when the cut norm is
sufficiently small. This proves the positive direction.

For the converse we give explicit graphons. The inequality
$k^2>8l(5k+4l)$ is equivalent to $k/l>20+12\sqrt3$;
equality is impossible for the integer parameters under consideration.

For each prime $p$, take the projective plane over $\mathbb F_p$ \cite{Dembowski}, and put
$N=p^2+p+1$. A random point of our probability space consists of a
uniform projective line $\ell$ and independent fair signs
$\sigma_a$ at its $p+1$ points $a$. For two choices $(\ell,\sigma)$
and $(m,\tau)$ on distinct lines put $K=\sigma_a\tau_a$ at their
unique intersection $a$, and put $K=0$ for equal lines. Then $K$ has
zero row integrals. Its rooted triangle density is constant by symmetry:
collineations are transitive on lines, and simultaneously changing the
sign at a fixed projective point on every line preserves $K$.
Furthermore,
\[
 T_3=t(C_3,K)=\frac{p^3-p}{N^2},\qquad
 T_4=t(C_4,K)=\frac{p^4+p}{N^3}.
\]
Indeed, sign averaging forces all lines of a cycle to pass through one
point, with consecutive lines different. For a specified point the
number of cyclic sequences on its $p+1$ lines is
$p^j+(-1)^j p$ for a cycle of length $j$, the trace of
$(J-I)^j$ on $p+1$ symbols. The common point is unique whenever
the product is nonzero.

Adjoin an independent fair sign $z$ to each graphon point and define
\[
 U_p(x,y)=\mathbf1_{z_x=z_y}z_x\bigl(sK(x,y)+2b/p\bigr),
 \qquad s=1-1/p,\quad b=-\frac{k}{8(5k+4l)}.
\]
This is bounded by one and changes sign when all $z$'s are flipped.
Its row integral is $bz_x/p$. All odd-cardinality terms vanish in
$t(H,1+U_p)$, and this density equals $M_H(U_p)$. The two-edge
terms for $P$ are five adjacent pairs and one disjoint pair.
The latter has density zero. The rooted triangle in $U_p$ at $x$
has density $z_x(s^3T_3+(2b/p)^3)/4$, since the constant kernel
and $K$ have zero product as operators. Thus
\[
 t(P,1+U_p)=1+5b^2/p^2+\frac{b}{4p}
             \bigl(s^3T_3+(2b/p)^3\bigr).
\]
Likewise
\[
 t(C_4,1+U_p)=1+4b^2/p^2+
                    \tfrac18\bigl(s^4T_4+(2b/p)^4\bigr).
\]
As $p\to\infty$, $pT_3\to1$ and $p^2T_4\to1$. Multiplication
over components therefore gives
\[
 M_{kP\sqcup lC_4}(U_p)=
 1+\frac{(5k+4l)b^2+kb/4+l/8}{p^2}+o_{k,l}(p^{-2}).
\]
The coefficient of $p^{-2}$ is $l/8-k^2/(64(5k+4l))$, which is
strictly negative under our hypothesis. Finally
$\|U_p\|_\square\le t(C_4,U_p)^{1/4}=O(p^{-1/2})$, so these
witnesses approach zero in the cut norm.

\section{Rooted cycle estimates}
\paragraph{A matrix inequality for cycles of different lengths.}
For each integer $j\ge3$, let $r_j(x)$ be the rooted $j$-cycle density,
and put $\tau_j=\int r_j=t(C_j,U)$. For any finite list of such lengths
define the matrix $Q$ by $Q_{ij}=t(C_{i+j-2},U)$, indexed by the lengths.
Then
\begin{equation}\label{eq:flags-ellipsoid}
   Q\ \succeq\ \tau\tau^{\mathsf T}+2\operatorname{Cov}((r_i)_i).
\end{equation}
Here the covariance is taken at a single uniform root. Indeed, for any
real coefficients $b_j$ write $r=\sum b_jr_j$,
$B=\sum b_j T_U^{j-1}$ and $s=\int r$. The kernel of $B$ is symmetric,
and $\|B\|_{\mathrm{HS}}^2=b^{\mathsf T}Qb$. Symmetrize before applying
Cauchy--Schwarz to obtain for every real $h\in L^2$
\[
 \langle h,r\rangle^2=
 \left(\int \frac{h(x)+h(y)}2 U(x,y)B(x,y)\,dx\,dy\right)^2
 \le\frac{\|B\|_{\mathrm{HS}}^2}{2}
       \left(\|h\|_2^2+\left(\int h\right)^2\right).
\]
Use $h=2r-s$ to obtain $s^2+2\operatorname{Var}(r)\le b^{\mathsf T}Qb$,
which proves \eqref{eq:flags-ellipsoid}. In particular, for each rooted
graph $F$ with root flag $f=t_x(F,U)$,
\[
 \left(\sum_j b_j[t(F\vee C_j,U)-t(F,U)\tau_j]\right)^2
 \le\frac{t(F\vee F,U)-t(F,U)^2}{2}
        \ b^{\mathsf T}(Q-\tau\tau^{\mathsf T})b.
\]

\paragraph{Sharp rooted tests at longer lengths.}
For fixed odd $g$, use the signed projective-plane kernel from the preceding paw construction. The same sign averaging gives rooted $j$-cycle value $(p^j+(-1)^jp)/(p^2+p+1)^{j-1}\sim p^{2-j}$ for each fixed $j\ge3$. Write $w=p^{2-g}$ and replace $K$ by $(1-|\delta|)K+\delta$ with $\delta=bw$ for any fixed real $b$. This has constant degree $\delta$ and rooted $g$-cycle density $(1-|\delta|)^g t(C_g,K)+\delta^g$, since $K\mathbf1=0$. Thus the degree and cycle means, divided by $w$, tend to $(b,1)$ and $t(C_{2g-2},U)/w^2\to1$. For the centered test take two equal classes with the shifted kernel on one, its negative on the other, and zero across. The two possible normalized degree and rooted-cycle values divided by $w$ tend to $\pm(b/2,2^{1-g})$. The global means vanish and $t(C_{2g-2},U)$ is asymptotic to twice the variance of the rooted cycle, since $2^{1-(2g-2)}=2(2^{1-g})^2$. These constructions realize either sign and any required finite ratio for the covariance test, and converge to zero in cut norm.
\section{From paws to arbitrary cactus graphs}\label{sec:cactus}
Let $H$ be any finite simple graph whose blocks are edges and cycles, allowing
a disconnected graph and arbitrary degrees. Suppose its shortest odd cycle
has length $g$ and its even cycles have length at least $2g-2$. Write
$m=e(H)$, $b$ for its number of $g$-cycles, $c$ for its number of
$(2g-2)$-cycles, and $k_x$ for the number of $g$-cycles through $x$. Put
\[
 A=\sum_x\binom{d_x}{2},\qquad I=\sum_xk_x(d_x-2),\qquad
 J=\sum_x\binom{k_x}{2}.
\]
Here $I$ counts incident pairs consisting of a shortest odd cycle and a
further edge, and $J$ counts intersecting pairs of shortest odd cycles.
Define the two discriminants
\begin{align*}
 D_1&=4A(J+2c)-I^2,\\
 D_2&=4\binom m2\left(c+\binom b2\right)-b^2(m-g)^2 .
\end{align*}
If $c>0$ and both discriminants are positive, $H$ is strictly cut-locally
common: its commonness inequality is strict off the constant in a cut
neighbourhood of $1/2$. If either discriminant is negative, $H$ is
cut-locally uncommon, including when $c=0$. Thus this is an exact
classification whenever $c>0$ and both discriminants are nonzero.
If instead the shortest even cycle has length $s<2g-2$, then $H$ is
strictly cut-locally common.

\paragraph{Signed subgraph expansion.}
Use $T=T_U$, $|U|\le1$, $D=T\mathbf1$, $R(x)=T^g(x,x)$, with the diagonal
interpreted by the rooted cycle integral. Put $a=\int D$, $\tau=\int R$,
$d=\int D^2$, $q=t(C_{2g-2},U)$ and $E=d+q$. Set
$v=\operatorname{Var}(D)$, $z=\operatorname{Var}(R)$, $w=q-\tau^2$, and
$M_H(U)=\tfrac12(t(H,1+U)+t(H,1-U))$. As $U\to0$ in cut norm,
\begin{align*}
 M_H(U)-1
  ={}& Av+I\operatorname{Cov}(D,R)+Jz+cw \\
    &+\binom m2 a^2+b(m-g)a\tau+
                       \left(c+\binom b2\right)\tau^2\\
    &+\sum_x\sum_{j\ge2}\binom{d_x}{2j}\int D^{2j}+o_H(E).
\end{align*}
The even stars of order at least four in the last line can contribute at
order $E$ and have nonnegative density.

Here are details justifying every discarded term. Let $\rho=\|T\|_{\rm op}$
and $R_h(x)=T^h(x,x)$ for $h\ge3$. We have $\rho\to0$ by bounded-kernel
counting for the four-cycle and the Schatten norm bound. Since
$\|U(x,\cdot)\|_2\le1$, one has $\|R_h\|_\infty\le\rho^{h-2}$.
Writing $R_h(x)=\int U(x,y)T^{h-1}(y,x)\,dy$ and applying
Cauchy--Schwarz gives
\[
 \|R_h\|_2^2\le\operatorname{Tr}(T^{2h-2})
             \le\rho^{2(h-g)}q\quad(h\ge g).
\]
Every cycle in a selected subgraph has length at least $g$.

Consider a connected component of an edge selection. If its block-cut
tree has a path between two endblocks containing an intermediate block,
integrate the two endblocks to factors $D$ (a terminal edge) or $R_h$
(a terminal cycle) at their cutvertices. Each has $L^2$ norm
$O(\sqrt E)$. Integrating the branches off the connecting path gives
multipliers at single vertices bounded in absolute value by one. Every
intermediate edge on the path then has operator norm at most $\rho$,
after treating vertex weights as multipliers. Across an intermediate
cycle the entrance and exit are distinct cutvertices. Integrating its
two arcs separately gives the pointwise product of their two kernels.
Both are bounded by one, and an arc of length $u\ge2$ has
Hilbert--Schmidt norm at most $\rho^{u-1}$: use one Hilbert--Schmidt
factor $T$ and $u-1$ operator-norm factors, allowing all intervening
multipliers. At least one arc has that length by simplicity. Thus the
cycle transfer has operator norm $o(1)$ as well. The selected component
has signed density $o(E)$.

In the remaining case there is one block or all blocks share a single
vertex. For a shared vertex the density is an integral of a product of
factors $D$ and $R_h$. With at least two $D$ factors, any cycle factor
costs $o(d)$. With at least two cycle factors, a third cycle costs
$o(q)$; an extra $D$ costs $o(E)$ by applying Cauchy--Schwarz to $D$
and one cycle and taking the supremum norm of the other. With exactly
one $D$ and one cycle only $h=g$ contributes at order $E$. With just
two cycles both must have length $g$. For a bare even cycle of length
$h>2g-2$ the trace bound is $\rho^{h-2g+2}q$. For a bare odd cycle of
length $h>g$ the integral is $o(\sqrt q)$. For pure stars of at least
two edges the density is $O(d)$, including stars of odd order.
Consequently among disconnected selections of even edge size the only
order-$E$ terms comprise two components, each a single edge or a bare
$g$-cycle. Every further nonempty component has density $o(1)$, and
all the individual components are $O(\sqrt E)$.
Counting two edges meeting or disjoint, a cycle-edge pair (intersecting
or disjoint), and two shortest cycles (intersecting or disjoint), and
averaging the signs yields the formula.

\paragraph{The two sharp quadratic tests.}
The rooted-cycle inequality gives $w\ge2z$, and
$|\operatorname{Cov}(D,R)|\le\sqrt{vz}$. If $D_1>0$ and $c>0$, the
first line of the expansion bounds below a positive multiple of
$v+z+(w-2z)$. If $D_2>0$, the scalar form likewise controls $a^2+\tau^2$.
Together these quantities control $E$, and the even-star terms are
nonnegative. If $E=0$, the trace of the even power gives $U=0$.
If $D_1<0$, use the symmetric two-block projective-plane construction
for the rooted-cycle inequality: its means vanish and it realizes $w=2z$
and either sign of maximal covariance to leading order, with arbitrary
ratio between $\sqrt v$ and $\sqrt z$ by shifting the two blocks.
If $D_2<0$, the one-block version realizes $q\sim\tau^2$, $z=v=0$
and arbitrary limiting ratio $a/\tau$. The row degrees in both
constructions vanish uniformly; hence all higher even star terms are
$o(d)$. In each case choose the ratio in a strictly negative direction.

For the case $s<2g-2$, redo the same expansion with
$q_s=\operatorname{Tr}(T^s)$. Each cycle length $h$ in $H$ satisfies
$2h-2>s$, so $\|R_h\|_2=o(\sqrt{q_s})$ by the same trace estimate.
The two-edge terms $A d+(\binom m2-A)a^2$, the longer even stars,
and the bare $s$-cycles are the only surviving terms of order $d+q_s$.
They control $d+q_s$ from below, proving the assertion.

\paragraph{Two reorderings of the same blocks.}
Take a linear chain of $b\ge1$ triangles and two squares. Join consecutive
cycles by a bridge and use two distinct attachment vertices on each
interior cycle. With squares at both ends, $m=4b+9$, $A=7b+12$, $I=2b$,
$J=0$. The scalar discriminant equals
\[
  2m(m-1)c+b^2(5m-9)-bm(m-1)
  =4b^3+32b^2+200b+288>0\qquad(c=2).
\]
The other test reduces to $b^2<28b+48$. Thus this connected graph is
cut-locally common exactly for $b\le29$. For $b=30$ move both squares
to interior positions so the two endpoints are triangles. Now $I=58$
and $58^2<8\cdot222\cdot2<60^2$. This reordering is strictly cut-locally
common, and the original graph is cut-locally uncommon. Each graph has 98 vertices and 129 edges, and they have the same degree sequence and block multiset. Both are locally common in the uniform norm.

\paragraph{When the first even cycle is longer.}
There is a complementary criterion for many cacti that have no cycle of
the matching even length. Suppose $s$, the even girth, exceeds $2g-2$.
If $s$ is finite assume all odd cycle lengths $h>g$ in $H$ satisfy
$2h-2>s$. If $s=\infty$ assume all cycles have length $g$. With $c=0$
the same two strictly positive discriminants now suffice for cut-local
commonness; a negative discriminant still gives failure. To see why more
can be concluded here, use
\[
 E'=d+\|R_g\|_2^2+q_s,\qquad
 q_s=\operatorname{Tr}(T^s)
\]
with $q_s=0$ when $s=\infty$. Every other rooted cycle factor of length
$h$ has norm $o(\sqrt{q_s})$ since $2h-2>s$. A bare even cycle of
length $s$ contributes $q_s$, and longer even cycles cost $o(q_s)$.
The endblock proof therefore gives the displayed expansion with $c=0$,
an additional nonnegative term $\# C_s(H)q_s$ for finite $s$, and
error $o(E')$. The strict scalar and centered quadratic forms, together
with this additional term, control $E'$. At $E'=0$ all nonempty signed
selections have zero density by the same decomposition. For finite $s$,
$E'=0$ implies $U=0$. In particular the criterion covers every cactus
whose cycles have a single common odd length and every cactus with exactly
one odd cycle length and any larger finite even girth, except for equality
in one of the two tests.

\paragraph{Equal odd cycles and leaves at one vertex.}
Let $H_{g,k,\ell}$ consist of $k\ge2$ copies of an odd $g$-cycle
meeting at a single vertex, with $\ell$ pendant leaves also attached
there. Put $t=2k+\ell$. Then
$A=\binom{t}{2}+(g-1)k$, $I=k(t-2)$, $J=\binom{k}{2}$,
$m=gk+\ell$, $b=k$, $c=0$. Therefore
\[
 D_1/k=2gk(k-1)-\ell(\ell+k-1),\qquad
 D_2/k=g(g-1)k(k-1)-\ell(\ell+k-1).
\]
It follows that each strict inequality
\[
 \ell(\ell+k-1)<2gk(k-1),\qquad
 \ell(\ell+k-1)>2gk(k-1)
\]
implies cut-local commonness and cut-local uncommonness, respectively.
For $g\in\{3,5,7,9\}$ equality always gives uncommonness even under
arbitrarily small uniform perturbations. Thus for those four lengths the
first strict inequality is an exact criterion. For $g=3$ the allowed
integers are exactly $\ell\le2k-1$ for $k\ge3$, and $\ell\le2$ for
$k=2$. For $g=5$ and $k=6$, for example, $\ell=15$ is a genuine
integer equality case and already fails.

We give the higher-order calculation that resolves these boundaries.
On the four-point space write a vertex as two independent fair signs
$(z,s)$. For small $a>0$ take
\[
 U((z,s),(w,t))=a(z+w)+2\lambda z\mathbf1_{z=w}st.
\]
Flipping both block signs exchanges the colours. The normalized kernel
$G=1+U$ has degrees $1+az$. Its operator on $\operatorname{span}(1,z)$
has matrix $B=\left(\begin{smallmatrix}1&a\\ a&0\end{smallmatrix}\right)$;
the other two normalized sign modes $\sqrt2\,s\mathbf1_{z=\pm1}$
have eigenvalues $\pm\lambda$. Consequently its rooted $g$-cycle
density is $X+Yz$, where $X=\operatorname{Tr}(B^g)$ and
$Y=2(B^g)_{01}+2\lambda^g$. The monochromatic normalized objective
is exactly $\mathbb E_z(1+az)^\ell(X+Yz)^k$.
Write $h=\ell/(k-1)$. Its minimum over $|Y|<X$ is
\[
 \frac{X^k}{Z_h^{k-1}},\qquad
 Z_h=\tfrac12\big[(1+a)^{-h}+(1-a)^{-h}\big].
\]
Indeed differentiation makes $X\pm Y$ proportional to $(1\pm a)^{-h}$.
The minimizing $Y$ is $O(a)$, so an appropriate real $\lambda=O(a^{1/g})$
exists and $\|U\|_\infty\to0$.
If $D_1<0$, the coefficient of $a^2$ in the log of the minimum is
$gk-(k-1)h(h+1)/2<0$. Thus the same four-point construction witnesses
every strict negative case even in the uniform norm.
At equality in $D_1$ one has $h(h+1)=2gk/(k-1)$. Let $x=a^2$.
The dominant eigenvalue $\lambda_+=(1+\sqrt{1+4x})/2$ of $B$ has
$\log\lambda_+=x-3x^2/2+10x^3/3+O(x^4)$. Its other eigenvalue is
$O(x)$, so $\log X=g\log\lambda_++O(x^g)$. Expansion gives
\[
 \log(X^k/Z_h^{k-1})=\frac{gk}{6}(h-4)(h+3)x^2+O(x^3).
\]
For $h<4$ the boundary is thus uncommon for every odd $g$.
For $h=4$, $gk=10(k-1)$, and $g\ge5$ for integer $k\ge2$;
$Z_4=(1+6x+x^2)/(1-x)^4$. The $x^3$ coefficient in the log ratio is
$-34(k-1)$, so these cases are uncommon too. For $g=3,5$ one has
$h\le4$ at equality. For $g=7$, $h>4$ requires $k=2,3$, and for
$g=9$ it requires $2\le k\le9$. None of those finite exceptions gives
an integer $\ell$: in each case
$(k-1)((8g+1)k-1)$ lies strictly between successive squares.
\subsection{The remaining equality cases for odd-cycle bouquets}
Let $k\ge2$ odd cycles of the same length $g\ge3$ meet only at their
common vertex, where $\ell$ further leaves are attached. Here and below
$k$ is an arbitrary integer at least two, and it is $g$ that is odd. Write
$h=\ell/(k-1)$ and suppose
\[
 \ell(\ell+k-1)=2gk(k-1),\qquad h>4 .
\]
Then this graph is cut-locally common. Together with the preceding
strict tests and four-step witnesses, this decides every integer
triple $(g,k,\ell)$: commonness near the constant holds for
$\ell(\ell+k-1)<2gk(k-1)$, as well as at equality precisely when
$h>4$. For example, $g=11$, $k=9$, $\ell=36$ is an equality case on
the common side ($h=9/2$).

\begin{proof}
Let $\rho=\|T_U\|_{\rm op}\to0$, $D=T_U\mathbf1$, $a=\int D$,
$d=\int D^2$, $L=T_U D$ and
\[
    S=a^2+\int D^4+\|L\|_2^2.
\]
We have $S\to0$, $d^2\le\int D^4$, $\int L=d$ and
$\|L\|_\infty\le\sqrt d$. If $D=0$ the two normalized colours are
regular; their rooted $g$-cycle densities are $1\pm R_g$, with
$R_g(x)=T_U^g(x,x)$, by expanding over edge subsets. Thus averaging
$(1\pm R_g)^k$ gives at least one. We may therefore assume $S>0$.
Write $r_\sigma(x)=t_x(C_g,1+\sigma U)$ and
$Y=(r_++r_-)/2-1$.

We first record two expansions, with $T=T_U$:
\begin{align}
 \int Y
  &=g d+\tfrac{g(g-3)}2 a^2+g\|L\|_2^2
                       +\tfrac{g(g-5)}2d^2+o(S),\label{eq:bouq-mean4}\\
 Y&=D^2+2L+(g-3)d+o_{L^2}(\sqrt S).\label{eq:bouq-row4}
\end{align}
The assumptions on $h$ imply $g\ge7$, more than enough to count the
edge sets in these expansions. In the sign average every nonempty
selection is a proper union of paths of even total length. Let
$p_j=\langle\mathbf1,T^j\mathbf1\rangle$. Then
$p_1=a$, $p_2=d$, $|p_3|\le\sqrt d\|L\|_2$, and
$|p_j|\le\rho^{j-4}\|L\|_2^2$ for $j\ge4$.
For two edges there are $g$ adjacent pairs. For four edges the
only terms of order $S$ are a four-edge path, occurring $g$ times,
and two two-edge paths, occurring $g(g-5)/2$ times: among unordered
pairs of starts of adjacent edge pairs remove pairs at cyclic distance
one or two. Terms of type $(3,1)$ are $o(S)$ by the bound for $p_3$;
the other partitions of four edges each give $o(S)$ as well.
All partitions of an even number at least six contribute $o(S)$:
a single path of length at least six carries an extra $\rho^2$,
a path of length at least four accompanied by another nonempty path
costs $o(S)$, two paths of length three contribute at most
$d\|L\|_2^2$, and products of at least three of $p_1,p_2,p_3$
are $o(S)$ since each is $O(\sqrt S)$. This proves
\eqref{eq:bouq-mean4}.

For a rooted selection the path containing the root contributes
$(T^i\mathbf1)(T^j\mathbf1)$ for its two arc lengths from the root,
with zero length allowed. If a length is at least three, that factor
is $o_{L^2}(\sqrt S)$, as the other factor is bounded by one.
Two lengths of two give $L^2=o_{L^2}(\sqrt S)$. A term $DL$ has an
additional nontrivial component in the even selection, so it costs
$o_{L^2}(\sqrt S)$ too. The same argument removes additional
nontrivial components with a factor $D^2$ or $L$ at the root.
A rooted single-edge factor $D$ is multiplied by a fixed product of
nontrivial path densities, each $O(\sqrt S)$, and $\|D\|_2=o(1)$.
If the root is isolated, all selections of size at least four are
$O(S)$ in absolute value by the same estimates as in
\eqref{eq:bouq-mean4}. This leaves the adjacent two-edge selections
with root central, terminal, or isolated: their contributions are
$D^2$, $2L$, and $(g-3)d$. The disjoint pair with isolated root gives
$O(a^2)=o(\sqrt S)$. This proves \eqref{eq:bouq-row4}.

Write $\Phi(x)=\tfrac12\sum_\sigma(1+\sigma D(x))^\ell r_\sigma(x)^k$,
so $M=\int\Phi$. For $|D|<1$ the power-mean optimization over two
nonnegative numbers with fixed mean gives
\[
 \Phi\ge(1+Y)^k Z_h(D)^{1-k},\qquad
 Z_h(t)=\tfrac12[(1+t)^{-h}+(1-t)^{-h}].
\]
Put $z=h(h+1)/2=kg/(k-1)$, $w=h(h+1)(h+2)(h+3)/24$,
and $B=k(k-1)/2$. For a fixed small $\delta>0$ first restrict to
$|D|\le\delta$. Uniformly in all vertices one has
$r_\sigma=(1+\sigma D)^2+O_g(\rho)$, since this rooted density
equals the inner product of the root row against its image under
$(T_{1+\sigma U})^{g-2}$, and this power differs from the constant-one
operator by $O_g(\rho)$ in operator norm. In particular
$|Y|\le\delta^2+O_g(\rho)$ on the restricted set.
Taylor expansion to degree two in $Y,D^2$ gives there
\begin{align*}
 \Phi\ge{}&1+kY-(k-1)zD^2+B(Y-zD^2)^2-(k-1)wD^4\\
            &\hspace{20mm}-O_{g,k,\ell}(\delta^2+\rho)(Y^2+D^4).
\end{align*}
On the exceptional set $|D|>\delta$, the uniform estimate for
$r_\sigma$ instead gives, for all sufficiently small $\rho$ at fixed
$\delta$,
\[
 \Phi\ge1+kY-(k-1)zD^2+D^4 .
\]
Indeed up to a uniform $o(1)$, $Y=D^2$ and $\Phi$ is the sign average
of $(1\pm D)^{2k+\ell}$. That average is at least
$1+\binom{2k+\ell}{2}D^2$, whereas $k-(k-1)z=k(1-g)<0$.

Let $V=D^2\mathbf1_{|D|\le\delta}$ and $\bar V=\int V$. The exceptional
set has measure $O_\delta(S)$, so $\bar V=d+O_\delta(S)$, and the
integral of $(|L|+d)^2$ on that set is $o_\delta(S)$. Substitute
\eqref{eq:bouq-mean4} and \eqref{eq:bouq-row4} into the integrated
lower bound. In the square term replace the truncated constant $d$
and function $L$ by their full-space versions, as justified by this
exceptional-set bound. The term $kgd$ cancels $(k-1)z d$.
Center the square at the means of $V$ and $L$, recalling $\int L=d$.
The result is
\begin{align*}
 M-1\ \ge{}&
 \tfrac{kg(g-3)}2a^2 + C_0 d^2+\int_{|D|>\delta}D^4\\
 &+kg\|L-d\|_2^2+B\|2(L-d)+(1-z)(V-\bar V)\|_2^2
                   -(k-1)w\|V-\bar V\|_2^2\\
 &-O_{g,k,\ell}(\delta^2)S+o_{g,k,\ell,\delta}(S),
\end{align*}
where
\[
 C_0=\tfrac{kg(g-3)}2+B(g-z)^2-(k-1)w
     =\tfrac{kg}{6}(h-4)(h+3)>0.
\]
The centered quadratic form on the second line is positive definite.
Indeed, minimizing the first two squared terms over $L-d$ for fixed
$V-\bar V$ gives coefficient $kgB(1-z)^2/(kg+4B)$.
It exceeds $(k-1)w$ precisely when
$6k(z-1)^2>(z+2k)(h+2)(h+3)$. The ratio $k/(z+2k)$ increases in
$k$, and for $k=2$ the difference equals
$(h-3)(h+2)(5h^2+11h+4)/2>0$. All the positive terms together
therefore dominate a fixed positive multiple of $S$:
$\int D^4=\int_{|D|>\delta}D^4+\|V-\bar V\|_2^2+\bar V^2$ and
$\|L\|_2^2=\|L-d\|_2^2+d^2$. Choose $\delta$ sufficiently small
and then $\rho$ sufficiently small to absorb the two remainders.
This proves the result.
\end{proof}
\section{A connected witness for the first question}
Six triangles share one vertex, and eleven leaves are added at that vertex. This graph has 24 vertices. The preceding bouquet test gives cut-local commonness, since $11(11+6-1)=176<6\cdot6\cdot5=180$. We give a short global witness so the two parts of the separation can be checked independently.

Divide the space into two equal parts and divide each of those parts again into two equal cells. Red has weight one between the main parts, weight $2u$ between the two cells within each main part, and zero inside each cell, with $u=51/400$. This colouring is vertex-transitive. The normalized degrees are $1+u$ in red and $1-u$ in blue. A red triangle uses a within-part edge, which gives normalized triangle density $6u$; in blue a triangle lies in one main part and the normalized density is $2+6u^2-6u$. These are also the rooted triangle densities at every vertex. Integrating the eleven leaves and the six triangle blocks gives the normalized monochromatic density
\[
 \tfrac12(6u)^6(1+u)^{11}+\tfrac12(2+6u^2-6u)^6(1-u)^{11}<0.99957<1 .
\]

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=.91]
\foreach \theta in {0,24,...,120}{
  \draw[black!76] (0,0)--(\theta:1.65)--(\theta+13:1.65)--cycle;
  \fill[inkorange] (\theta:1.65) circle (2.1pt);\fill[inkorange] (\theta+13:1.65) circle (2.1pt);}
\foreach \theta in {154,172,...,334}{\draw[black!62] (0,0)--(\theta:1.3);\fill[inkblue] (\theta:1.3) circle (2.1pt);}
\fill (0,0) circle (3pt);
\begin{scope}[shift={(3.3,-1.1)}]
\foreach \i in {0,1,2,3}{\foreach \j in {0,1,2,3}{
\pgfmathtruncatemacro{\cell}{int(\i/2)==int(\j/2) ? (\i==\j ? 0 : 1) : 2}
\ifcase\cell\def\colour{white}\def\entry{0}\or\def\colour{blue!21}\def\entry{2u}\or\def\colour{blue!52}\def\entry{1}\fi
\filldraw[fill=\colour,draw=black!22] (.59*\i,1.77-.59*\j) rectangle (.59*\i+.59,1.77-.59*\j+.59);
\node at (.59*\i+.295,1.77-.59*\j+.295){\small $\entry$};}}
\end{scope}
\end{tikzpicture}
\caption{Six triangles and eleven leaves share a root. The four equal cells on the right give the red probabilities in a colouring witnessing global uncommonness.}
\end{figure}

All factors are rational. Thus a connected graph is globally uncommon and satisfies both local tests.
\section{The exact disjoint-union threshold for every pair of lengths}
Let $P_g=L_g$ be the $g$-cycle with a pendant edge, for an odd $g\ge3$.
For even $h\ge4$ and positive integers $u,l$, the graph $uP_g\sqcup lC_h$
is cut-locally common precisely in the following cases:
\[
 h<2g-2,\qquad\text{or}\qquad h=2g-2\ \text{ and } \frac{u}{l}<4\big(g+2+\sqrt{g^2+5g+3}\big).
\]
For $h>2g-2$, the negative conclusion holds even on self-complementary
colourings arbitrarily close in cut norm to $1/2$. The short-cycle
statement follows from the preceding cactus theorem. In the long-cycle
case $J=c=0$ and $I=u>0$, so its centered discriminant is negative.
For the matching case put $Q_g=C_{2g-2}$. Below $n$ counts the shortest
odd cycles and $s$ the incidences of these cycles with a further edge.
The two tests are exactly the cactus discriminants.
For $uP_g\sqcup lQ_g$ we have $n=s=u$, $m=(g+1)u+(2g-2)l$ and
$A=(g+2)u+(2g-2)l$. Four times the determinant of the mean form is
\begin{align*}
 &(g^2-g-2)u^3+
 \bigl[(2g^2-2g+8)l-g^2+g+1\bigr]u^2\\
 &\quad+\bigl[(4g^2+8g-12)l^2-4l\bigr]u+
  (g-1)l^2[8(g-1)l-4],
\end{align*}
which is strictly positive. Thus only the covariance form matters,
and it is positive definite exactly when $u^2<8lA$. Its positive
threshold is the quantity in the theorem. The radicand lies strictly
between $(g+2)^2$ and $(g+3)^2$ so equality cannot occur. For a single compensating $C_{2g-2}$ the maximum
integer $u$ is 40 at $g=3$ and $8g+17$ for every odd $g\ge5$. For the latter
claim, square the comparisons $g+9/4<\sqrt{g^2+5g+3}<g+5/2$; the lower
one holds for $g>33/8$.
Finally if $\|U\|_\infty\to0$ then
$|\operatorname{Cov}(D,R)|=o(\sqrt{dq})$ by the symmetrized Cauchy--Schwarz bound proved above, retaining the factor $\|U\|_\infty$ before squaring.
This removes the negative cross term for any fixed $u,l$, so at the matching length $h=2g-2$ the family is locally common in the uniform norm for all ratios. For longer $h$ there is a uniformly small witness as well: start from the zero-degree three-class kernel $B$ in the census incidence construction. Its rooted $g$-cycle function $\tau$ has zero mean and nonzero variance. Put $U=zB-az^g(\tau(x)+\tau(y))$. In a paw-cycle component the only order-$2g$ contributions to the even expansion come from two incident degree terms and from one pendant edge meeting its $g$-cycle; distinct components have zero signed mean on odd selections by the class symmetry. The latter coefficient is negative and linear in $a$, the former nonnegative and quadratic in $a$. If $h=2g$, an additional $h$-cycle term can be made arbitrarily small relative to $\|\tau\|_2^2$ by enlarging the class ratio in $B$; for $h>2g$ there is no such term. See the explicit calculation in the appendix. Choosing $a$ and then $z>0$ sufficiently small proves uniform local failure.

\paragraph{A threshold governed by edge density.}
For $H=3C_3\sqcup C_4\sqcup hK_2$ there is no incident cycle--edge
covariance term and $m=13+h$. Four times the determinant of the mean
form is $-m^2+46m-81$, whose larger root is $23+8\sqrt7$.
The smaller root is less than 13. Thus this graph is cut-locally
common exactly when $0\le h\le31$; for every $h\ge32$ it admits
a regular witness arbitrarily close to random in cut norm.
\section{Equality in the scalar discriminant}
\label{sec:paw-fourth-gap}
For $H=nC_g\sqcup lC_{2g-2}\sqcup hK_2$, where $g\ge3$ is odd,
$n,l\ge1$ and $h\ge0$, set $m=gn+(2g-2)l+h$. Then $H$ is cut-locally
common exactly when
\[
     B=m(m-1)\big(2l+n(n-1)\big)-n^2(m-g)^2\ \ge0 .
\]
In each affirmative case the local inequality is strict away from $W=1/2$.
Equality in the test occurs. For example,
$g=7$, $n=140$, $l=17$ and $h=1217$ give $B=0$.
The strict cases follow from the cactus calculation.
We provide the additional argument for $B=0$.

\paragraph{A fourth-moment gap for an odd cycle.}
For nonzero symmetric kernels $|U|\le1$ let $T=T_U$,
$\rho=\|T\|_{\rm op}$, $S=T^{g-1}$, $q=\operatorname{Tr}(T^{2g-2})>0$,
$\tau=\operatorname{Tr}(T^g)$ and $D=q-\tau^2$. As $\rho\to0$,
\begin{equation}\label{eq:extra-fourth-gap}
           D\ \ge\ (2-o(1))\frac{q^2}{\rho^{2g-6}} .
\end{equation}
At $U=0$ the unscaled inequalities hold as equalities. For $g\ge5$ the
quotient $D/q^2$ tends to infinity. To prove this, first note that
$q\le\rho^{2g-4}\|T\|_{\rm HS}^2\le\rho^{2g-4}$.
For sequences where $D/q$ is bounded below by a positive constant,
\eqref{eq:extra-fourth-gap} follows since $\rho^{2g-6}/q\ge\rho^{-2}$.
By subsequence extraction we may therefore assume $D=o(q)$.
From $\langle S,T\rangle_{\rm HS}=\tau$, $\|T\|_{\rm HS}\le1$,
we obtain $\|S-\tau T\|_{\rm HS}\le\sqrt D$ and
$\|S\|_{\rm op}\le\sqrt D+|\tau|\rho=o(\sqrt q)$.
In particular $\operatorname{Tr}(S^4)=o(q^2)$.

Use the Gram representation $S(x,y)=\langle v_x,v_y\rangle$,
taking $v_x$ to be the row of $T^{(g-1)/2}$ in $L^2$.
These vectors have norm at most one. By composition and symmetry
$\int v_x\otimes v_x\,dx=S$. Write $Z=\int v_x^{\otimes4}dx$.
In the real fourth tensor power let $L$ be the sum of three tensors
obtained by putting a copy of $S$ along each pair in a partition of the
four coordinates into two unordered pairs. Directly in an eigenbasis of $S$,
\[
 \|L\|^2=3q^2+6\operatorname{Tr}(S^4),\qquad
 \langle Z,L\rangle=3\int\langle v_x,Sv_x\rangle^2 dx
       \ge 3(\operatorname{Tr}S^2)^2=3q^2 .
\]
The identities follow first on finite-dimensional projections and then
by Hilbert--Schmidt convergence. Consequently
\[
 \int S(x,y)^4\,dx\,dy=\|Z\|^2
 \ge\frac{3q^2}{1+2\operatorname{Tr}(S^4)/q^2}=(3-o(1))q^2 .
\]
Since $q=\int S(x,y)^2dx\,dy$ this gives
$\int(S(x,y)^2-\tau^2)^2dx\,dy\ge(2-o(1))q^2$.
But $|\tau|=|\int U(x,y)S(x,y)dx\,dy|\le\int|S(x,y)|dx\,dy$,
so $\int(|S(x,y)|-|\tau|)^2\le D$.
The kernel $S(x,y)$ is bounded by $\rho^{g-3}$ using the $L^2$ norms
of the end rows of $T$, and $|\tau|\le\sqrt q\le\rho^{g-2}$.
Factoring the difference of squares gives
$(2-o(1))q^2\le(1+\rho)^2\rho^{2g-6}D$.

\paragraph{Sharp order of the gap.}
For each fixed odd $g$ the powers in \eqref{eq:extra-fourth-gap}
are sharp, and the optimal leading constant lies between $2$ and $4$.
In each dimension $d$ a power of four there is a family of
$b=d/2+1$ real mutually unbiased orthonormal bases by Calderbank, Cameron, Kantor and Seidel \cite{CCKS}. Let $G$ be the Gram matrix of all $N=db$
basis vectors. The $N$-class kernel with entries $\sqrt d(G-I)$ is bounded
by one. The sum of the $b$ basis frame operators is $bI_d$; hence the kernel
operator has eigenvalues $\rho=(b-1)/(b\sqrt d)$ with multiplicity $d$
and $-\rho/(b-1)$ with multiplicity $d(b-1)$. It follows that
\[
 q=d\rho^{2g-2}(1+(b-1)^{3-2g}),\quad
 \tau=d\rho^g(1-(b-1)^{1-g}),\quad d\rho^2=(1-1/b)^2 .
\]
Substitution gives $(q-\tau^2)\rho^{2g-6}/q^2\to4$.

\paragraph{The boundary argument.}
Put $a=\langle\mathbf1,T\mathbf1\rangle$ and
$v=\|T\mathbf1-a\mathbf1\|_2^2$. For an $i$-edge signed path,
its density differs from $a^i$ by at most $C_i\rho^{i-2}v$ for $i\ge2$,
and the difference at $i=2$ is exactly $v$. Indeed apply Taylor's theorem
to $x^i$ on $[-\rho,\rho]$ under the spectral measure of $T$ at
$\mathbf1$, whose mean is $a$ and variance is $v$.

The components of a proper edge selection from a cycle are paths.
Their moments have magnitudes at most $\rho^i$ for length $i$.
The density of any such selection of $j\ge3$ edges differs from $a^j$
by $O_H(\rho^{j-2}v)$, by telescoping products. For $j=2$ the
difference is $v$ exactly when the selected edges are adjacent.
In the normalized colours $1+\sigma U$, the density of a cycle of
length $j=g$ or $2g-2$ is therefore
\[
 (1+\sigma a)^j+\sigma^j(t(C_j,U)-a^j)+jv+O_H(\rho v).
\]
Multiplying the finitely many factors and averaging signs gives, for $g\ge5$,
\[
 M_H(U)-1= Av+lD+Q(a,\tau)+O_H\big(\rho v+(a^2+q)^2\big),
\]
where $A=ng+(2g-2)l$ and
\[
 Q(a,\tau)=\binom m2a^2+n(m-g)a\tau+\big(l+\tbinom n2\big)\tau^2 .
\]
Here the $jv$ terms give $Av+O_H(\rho v)$ since all factors are
$1+O_H(\rho)$. In the remaining polynomial count $a,\tau$ as degree
one and $q$ as degree two. Only even weighted degrees survive the sign
average. The terms of weighted degree at most two give the displayed
quadratic and the $lD$ term; higher degrees cost $O_H((a^2+q)^2)$
since $\tau^2\le q$.

When $B=0$, $Q$ is a positive multiple of $(a+\beta\tau)^2$ for fixed
$\beta$. Thus $a^2+q\le C_H(Q+q)$ and the squared error is
$o(Q)+O_H(q^2)$. Since $A,l>0$ and $D/q^2\to\infty$, the positive
terms absorb the entire error for sufficiently small nonzero $U$.
Cut convergence to zero implies $\rho\to0$ by four-cycle counting.

For $g=3$ and $l\ge1$ the scalar discriminant cannot vanish. Indeed
vanishing implies
\[
 \frac{n^2}{m(m-1)}=\frac{n-2l}{5m-9}.
\]
Thus $n>2l$, $m\ge13$, and $n<m(m-1)/(5m-9)$. The reduced denominator
of the displayed ratio divides
$\gcd(m(m-1),5m-9)=\gcd(m,9)\gcd(m-1,4)$, a divisor of $36$.
But $0<n^2/(m(m-1))<m(m-1)/(5m-9)^2<1/18$ for $m>9$.
The ratio must equal $1/36$, making $m(m-1)$ a square.
These two consecutive coprime positive integers cannot both be squares.
\section{A second critical length}
Fix any odd $g\ge9$. For each even $4\le t\le g(g-1)/2$ form
\[
 H_t=\tfrac{g+1}{2}C_g\ \sqcup\ C_t\ \sqcup\big(g(g-1)/2-t\big)K_2 .
\]
All these graphs have exactly $g^2$ edges. They are cut-locally common
if and only if $t\le4g-6$, with the same threshold for local commonness
in the uniform norm. On the positive side the inequality is strict off
the constant in a cut neighbourhood. For example, five nine-cycles, one
even cycle, and enough detached edges to make 81 edges are cut-locally
common exactly when the even cycle has length at most 30. All members
are weakly locally common along each fixed signed perturbation.

\paragraph{Proof.}
Write $m=g^2$, $n=(g+1)/2$ and $h=m-gn-t$. For $T=T_U$, put
$\rho=\|T\|_{\rm op}$, $a=\int U$, $v=\|T\mathbf1-a\mathbf1\|^2$.
Let $P$ be the orthogonal projection off the constants, $B=PTP$,
$\xi=\operatorname{Tr}B^g$ and $\eta=\operatorname{Tr}B^t$.
For each fixed $j\ge3$,
\[
 \operatorname{Tr}T^j=a^j+\operatorname{Tr}B^j+O_j(\rho^{j-2}v).
\]
Indeed in the block expansion relative to the constants and their
orthogonal complement, every mixed term in the trace has at least two
off-diagonal factors. Take two of them in Hilbert--Schmidt norm
$\sqrt v$ and every remaining factor in operator norm at most $\rho$.
Using the path Taylor formula from Section~\ref{sec:paw-fourth-gap}, we obtain
\[
 M_{H_t}(U)=\tfrac12\sum_{\sigma=\pm1}(1+\sigma a)^h
 [(1+\sigma a)^g+\sigma\xi]^n
 [(1+\sigma a)^t+\eta]+(ng+t+O_H(\rho))v .
\]
The contribution multiplying $\eta$ is $1+o(1)$. First set $\eta=0$ in
this polynomial. At weighted degree two, assigning both $a,\xi$ degree
one, the result minus one is
\[
 \binom m2 a^2+n(m-g)a\xi+\binom n2\xi^2
    =\binom m2(a+\xi/(2g))^2 .
\]
At total degree four its value on $a=b\xi$, $b=-1/(2g)$, is $K\xi^4$,
where direct substitution into the binomial expansion gives
\[
 K=\sum_{j=0}^{\min(n,4)}
      \binom nj\binom{m-gj}{4-j} b^{4-j}
   =-\frac{g^2-1}{192g^2}.
\]
Only even total degrees survive the sign average. Writing
$u=a-b\xi$, the quartic away from that line differs from $K\xi^4$ by
$O_H(|u|(|u|+|\xi|)^3)=o(u^2+\xi^4)$, by
$|u\xi^3|\le |\xi|(u^2+\xi^4)/2$. The higher terms are likewise
$o(u^2+\xi^4)$. Thus
\[
 M_{H_t}(U)-1=
  (ng+t+o(1))v+\binom{m}{2}u^2+K\xi^4+(1+o(1))\eta
       +o(u^2+\xi^4).
\]

For $t>g$, the spectral moments of $B$ satisfy
$\eta\ge |\xi|^{(t-2)/(g-2)}$. Indeed the eigenvalues $\lambda_i$ of
$B$ have $\sum\lambda_i^2\le1$ and one applies the power-mean inequality
to $|\lambda_i|$ under the weights $\lambda_i^2$, with residual mass
at zero. Thus $\eta\ge\xi^4$ when $g<t\le4g-6$ since
$|\xi|\to0$. When $t<g$, absolute spectral moments give
$|\xi|\le\rho^{g-t}\eta$, and again $\eta\ge\xi^4$ for small $\rho$.
Since $K>-1$, all nonzero kernels give strict positivity in these cases:
if $\eta=v=u=0$, then $B=0$, $T\mathbf1=a\mathbf1$ and $a=0$, hence
$T=0$.

For $t>4g-6$, let $K_p$ be the projective-plane kernel of order $p$ used
in the preceding sharpness constructions, with row integrals zero and
$t(C_j,K_p)\sim p^{2-j}$. Put $s_p=1/\log p$,
$\xi=s_p^g t(C_g,K_p)$ and $U_p=s_pK_p+b\xi$. It is uniformly
small and regular, with $B=s_pT_{K_p}$, $u=v=0$. Now
\[
  \eta/\xi^4=(1+o(1))p^{4g-6-t}(\log p)^{4g-t}\longrightarrow0 .
\]
Since $K<0$, the expansion gives $M_{H_t}(U_p)<1$ eventually.
Finally along a fixed direction the leading two-edge coefficient is
strictly positive whenever the signed degree is nonzero with positive
probability. In a zero-degree direction $a=v=0$ exactly and the two-colour
expression equals $(1+\eta)((1+\xi)^n+(1-\xi)^n)/2\ge1$.
This verifies weak local commonness throughout.
\section{A complete classification for one odd cycle length}
\label{sec:paw-complete-cycles}
Suppose $H$ is the disjoint union of $n\ge1$ copies of an odd cycle
$C_g$, an arbitrary forest, and an arbitrary collection of even cycles.
Let $m=e(H)$, $t$ the shortest even cycle length (infinity if absent),
and $l$ its multiplicity (zero if absent). Put
\[
 B_j=m(m-1)\big(2j+n(n-1)\big)-n^2(m-g)^2 .
\]
Then the following rules determine cut-local commonness of $H$.
\begin{itemize}
\item If $t<2g-2$, then $H$ is cut-locally common.
\item If $t=2g-2$, then $H$ is cut-locally common exactly when $B_l\ge0$.
\item If $t>2g-2$ and $B_0\ne0$, then $H$ is cut-locally common exactly
when $B_0>0$.
\item If $t>2g-2$ and $B_0=0$, then $H$ is cut-locally common exactly
when $m<g(g+1)/2$ or $t\le4g-6$.
\end{itemize}
With at least one even cycle every positive case gives strict inequality
away from the constant colouring in a cut neighbourhood. For $t>2g-2$
the negative cases already fail locally in the uniform norm.

\paragraph{Centered expansion including the forest.}
Use the same notation $a,v,B,\xi,\eta$ as in the preceding section,
with $B=PT_UP$ and $\eta_j=\operatorname{Tr}B^j$ for even $j$.
Denote the multiples of the even cycles by $l_j$ and let
$Y=\sum_j l_j\eta_j$. All its summands are nonnegative.
Write $F$ for the detached forest, $h=e(F)$ and
$A_F=\sum_{x\in V(F)}\binom{d_x}2$. We claim
\[
 M_H(U)-1\ \ge\ (A+o(1))v+ f(a,\xi)-1 +(1+o(1))Y ,
 \qquad A=A_F+ng+\sum_j j l_j,
\]
where the exact scalar polynomial is
\[
 f(a,\xi)=\tfrac12\sum_{\sigma=\pm1}(1+\sigma a)^{m-gn}
             \big[(1+\sigma a)^g+\sigma\xi\big]^n .
\]
For regular $U$ the variance term vanishes and the estimate is an
equality with an $o(Y)$ error. In particular, it is exact for regular $U$
if there are no even cycles.

Indeed the cycle calculation above gives for an odd cycle the factor
$(1+\sigma a)^g+\sigma\xi+gv+O_H(\rho v)$ and for even length $j$ the
factor $(1+\sigma a)^j+\eta_j+jv+O_H(\rho v)$. Every factor is $1+o(1)$,
so all terms in which an $\eta_j$ is selected give, altogether,
$(1+o(1))Y$. For the forest expand around $1+\sigma a$, using
$V=U-a$ entrywise. Its rows integrate to $D_U-a$, of mean zero and squared
norm $v$; its entries are bounded by $2$ and its operator norm by
$2\rho$. A single selected edge vanishes. A selected star with $i\ge2$
edges gives $\int(D_U-a)^i=O_F(v)$. A selected tree that is not a star
has two leaves at distance at least three. Integrate these leaves and
bound the intervening path as in the cactus expansion, giving $O_F(\rho v)$.
Two nontrivial components cost $O_F(v^2)$. The two-edge stars give
$(A_F+o(1))v$. Each even star of higher order has positive multiplier
in either colour; each odd star gives $o(v)$ on averaging, since its two
multipliers apart from the sign are both $1+o(1)$. This proves the
claim, including equality for regular $U$ by exact elimination of leaves.

For $t<2g-2$ the first rule also follows from the cactus estimate. For
$t=2g-2$ the proof of the scalar-boundary theorem applies with
$B$ in place of $T$ for its fourth-moment estimate only after a
boundedness adjustment: $B$ need not be entrywise bounded by one.
Instead apply that estimate directly to $T$. Use
$|\operatorname{Tr}T^j-(a^j+\operatorname{Tr}B^j)|
\le C_j\rho^{j-2}v$, as shown above. Alternatively use the
uncentered cycle expansion directly. With $q=\operatorname{Tr}T^{2g-2}$
and $\tau=\operatorname{Tr}T^g$, the expansion in
Section~\ref{sec:paw-fourth-gap} still yields its lower bound
with the same quadratic $Q(a,\tau)$, error
$O_H(\rho v+(a^2+q)^2)$, and nonnegative contributions
$(1+o(1))\sum_{j>t}l_j\operatorname{Tr}T^j$.
Indeed each even cycle contributes its full trace times $1+o(1)$,
and subtracting $a^j$, $j\ge4$, costs $O_H(a^4)$; terms linear in
the shortest full trace have multiplier $1+O_H(a^2+q+v)$ after
sign averaging. Higher-degree even stars are retained or dropped as
above. Thus the arithmetic argument for $g=3$, and the fourth-moment
gap at $g\ge5$, apply unchanged. The already established strict cases
follow from the sharp leading quadratic test.

\paragraph{Above the first critical length.}
Assume $t>2g-2$, including $t=\infty$. The quadratic part of $f-1$ is
$Q_0(a,\xi)=\binom m2 a^2+n(m-g)a\xi+\binom n2\xi^2$,
and all odd total degrees vanish. If $B_0>0$ this form absorbs the
$O_H((a^2+\xi^2)^2)$ error. If $B_0<0$, choose a negative direction
$(a,\xi)=(b\xi,\xi)$ with fixed $b$. In the regular projective-plane
construction let $\epsilon_p=1/\log p$, $\xi=\epsilon_p^g t(C_g,K_p)$
and $U=\epsilon_p K_p+b\xi$. Then
$\eta_j=\epsilon_p^j t(C_j,K_p)$ and
$\eta_j/\xi^2\sim p^{2g-2-j}(\log p)^{2g-j}\to0$ for every even
cycle length present. This gives the negative case with $U\to0$ uniformly.

Suppose $B_0=0$. If $m=g$, the only nonisolated component is $C_g$.
It satisfies the asserted positive conclusion by commonness of odd cycles.
Otherwise put
\[
 d=(2g-1)m-g^2,\qquad n=\frac{m(m-1)}d,\qquad
 b=-\frac{m-g}{d},\qquad u=a-b\xi .
\]
These identities follow by solving $B_0=0$. In particular $n\ge2$
and $m\ge2g$. The quadratic is $\binom m2 u^2$. The fourth-degree
part of $f-1$ on its null line $a=b\xi$ equals $K\xi^4$, where
\begin{align*}
 K&=\sum_{j=0}^{\min(4,n)}\binom nj\binom{m-gj}{4-j}b^{4-j}\\
 &=\frac{gm(g-1)(m-g)^2(m-1)(g^2+g-2m)}{12d^4}.
\end{align*}
The second line is obtained by substituting $n=m(m-1)/d$ and
$b=-(m-g)/d$ into the first and collecting terms. Thus uniformly
$f-1=\binom m2 u^2+K\xi^4+o_H(u^2+\xi^4)$, as in the preceding
quartic expansion. The number $K$ cannot vanish: $m=g(g+1)/2$ would
require the integer $n=(g+1)(g+2)/(2(2g+1))$, whereas
$4(g+1)(g+2)\equiv3\pmod{2g+1}$. For $K>0$ this gives the asserted
positive result.

We show $K>-1$ whenever $K<0$. Since $d$ divides $m(m-1)$ and
$(2g-1)m\equiv g^2\pmod d$, $d$ divides $g^2(g-1)^2$. Moreover
$d\equiv-g^2\pmod{2g-1}$. As $g$ is coprime to $2g-1$, the positive
integer $e=g^2(g-1)^2/d$ satisfies
$e\equiv-(g-1)^2\equiv (g-1)/2\pmod{2g-1}$, using oddness of $g$.
Hence $e\ge(g-1)/2$ and $m=(d+g^2)/(2g-1)\le g^2$.
Also $d\ge gm$ since $m\ge2g$ and $(g-1)m\ge g^2$.
Substituting in the formula for the negative coefficient gives
$|K|<m/(6g^2)\le1/6$.

For $t\le4g-6$ the elementary spectral moment bound
$\eta_t\ge|\xi|^{(t-2)/(g-2)}\ge\xi^4$ holds, as $t>g$ and $|\xi|\le1$.
Thus $Y$ with coefficient $1+o(1)$ outweighs $|K|\xi^4$.
For $t>4g-6$, the regular uniformly small construction above gives
$\eta_j/\xi^4\sim p^{4g-6-j}(\log p)^{4g-j}\to0$ for every even
cycle length present, and $Y=0$ if none is present. Thus $K<0$ gives
failure, completing the classification. In the affirmative cases with
an even cycle, $Y=v=u=0$ forces $B=0$, $a=0$, and $T=0$.
\section{Balancing a one-parameter witness}
\label{sec:balancing}

For a graph $H$ with $m$ edges and a bounded symmetric real kernel $U$, set
\[
  P_U(t)=t(H,1+tU)=\sum_{j=0}^m c_jt^j .
\]
Here $c_0=1$, and $c_j$ is the sum of $t(F,U)$ over the $j$-edge
subsets $F$ of $H$. We say that $H$ is \emph{weakly locally common} if
for each fixed $U$ the even part of $P_U(t)$ is at least $1$ on a
neighbourhood of $0$. The neighbourhood may depend on $U$.

\paragraph{Theorem.}
If $H$ is not weakly locally common, then for each $\varepsilon>0$ there
is a graphon $W$ such that
\[
 \|W-1/2\|_\infty<\varepsilon,\qquad
 t(H,W)=t(H,1-W)<2^{-m}.
\]
In particular, the disjoint union of any positive number of copies of
$H$ is uncommon, with witnesses arbitrarily close to $1/2$.

\begin{proof}
Choose a fixed kernel $U$ witnessing failure of weak local commonness.
The first nonzero even coefficient of positive order, say $c_e$, is
negative. In particular $2\le e\le m$. Allow also a constant adjustment
$a$, and set
\[
 R(a,t)=t(H,1+a+tU)
       =\sum_{j=0}^m c_jt^j(1+a)^{m-j}.
\]
The complementary colour has normalized density $R(-a,-t)$.
Let $D(a,t)=(R(a,t)-R(-a,-t))/2$. Since $D(0,0)=0$ and
$\partial_aD(0,0)=m$, the implicit function theorem gives a real
analytic $a(t)$ near zero with $a(0)=0$ and $D(a(t),t)=0$.

If all odd coefficients $c_j$ vanish, $a(t)=0$ already equalizes the
colours, whose common density after normalization is
$1+c_et^e+o(t^e)<1$ for small positive $t$. Otherwise let $h$ be the
least odd $j$ with $c_j\ne0$. We have
$D(0,t)=c_ht^h+o(t^h)$ and
$D(a,t)-D(0,t)=a(m+o(1))$ as $(a,t)\to(0,0)$. Therefore
\[
 a(t)=-\frac{c_h}{m}t^h+o(t^h).
\]

To see the effect of this adjustment, put
$M(a,t)=(R(a,t)+R(-a,-t))/2$. A term with even $j$ in the defining sum
contributes $c_jt^j(1+O(a^2))$. For $j=0$, the factor is more precisely
$1+\binom m2a^2+O(a^4)$. A term with odd $j$ contributes
$c_jt^j((m-j)a+O(a^3))$. By the choices of $e$ and $h$, substitution of
$a(t)$ gives
\[
 M(a(t),t)
 =1+c_et^e+
   \frac{c_h^2(2h-m-1)}{2m}t^{2h}
   +o\!\left(t^{\min(e,2h)}\right).
\]
If $e<2h$, the leading correction is $c_et^e<0$. If $2h\le e$, then
$m\ge e\ge2h$, so the displayed coefficient of $t^{2h}$ arising from
the adjustment is strictly negative. When $2h=e$, the original
coefficient $c_e$ is negative as well. Hence the equalized densities
are strictly below $1$ after normalization. For all sufficiently small
positive $t$, $W=(1+a(t)+tU)/2$ is a graphon at the required distance
from $1/2$. The statement about disjoint unions follows by
multiplicativity.
\end{proof}

The change of direction in this argument can be necessary. For example,
let $H=C_3\sqcup C_5$. For a zero-row-sum kernel $U$, integration over
a leaf shows that every nonempty proper edge subset of a single cycle
has zero density in $U$. Thus
\[
 P_U(t)=(1+At^3)(1+Bt^5),\qquad
 A=t(C_3,U),\quad B=t(C_5,U).
\]
It is possible to have $A<0<B$. Take
$U(x,y)=\sum_{i=1}^5\lambda_i\chi_i(x)\chi_i(y)$ on the uniform
sign cube, where $\chi_i$ are its coordinate signs and the eigenvalues
are $3/2,-1,-1,-1,-1$. For $j=3,5$ the cycle density is
$\sum_i\lambda_i^j$. This witnesses failure of weak local commonness
for $H$. In contrast, for every $n\ge2$, the graph $nH$ is weakly locally
common. Indeed, if $U$ has nonzero row-sum function, the coefficient
of $t^2$ is positive, since each pair of adjacent edges contributes
the squared $L^2$-norm of that function and each disjoint pair contributes
the square of its integral. For zero-row-sum $U$ the relevant polynomial
is $(1+At^3)^n(1+Bt^5)^n$. Its first nonconstant even coefficient is
$\binom n2 A^2$ at order six if $A\ne0$, or $\binom n2B^2$ at order ten
if $A=0\ne B$. If $A=B=0$, the polynomial is constant. Nevertheless,
the theorem gives arbitrarily small equal-colour witnesses to the
uncommonness of every $nH$.
\section{A connected graph whose disjoint square is cut-locally common}
\label{sec:bowtie-power}

Let $B$ consist of two triangles meeting at a single vertex, with a
three-edge pendant path attached at one of the four vertices belonging
to exactly one triangle. Thus $B$ has eight vertices and nine edges.
The graph $B$ is locally uncommon even in $L^\infty$, whereas
$B\sqcup B$ is locally common in the cut norm. Moreover, $B\sqcup B$
satisfies the commonness bound on every regular graphon. Its global
commonness is open in this analysis.

\paragraph{The single copy.}
On two equal parts let $W(x,y)=p+\lambda\sigma_x\sigma_y$,
where $\sigma$ takes the values $1,-1$ on the two parts.
This graphon is vertex-transitive, has degree $p$, and has triangle
density $p^3+\lambda^3$. Its rooted triangle density has this same
constant value. Therefore
\[
 t(B,W)=p^3(p^3+\lambda^3)^2.
\]
Put $q=1-p$ and choose $\lambda^3=q^3-p^3$. For $p$ sufficiently
close to $1/2$ this is a graphon, and it converges uniformly to $1/2$
as $p\to1/2$. Its two colour densities sum to
\[
 p^3q^3(p^3+q^3)
 =2^{-8}(1-4x^2)^3(1+12x^2),\qquad x=p-1/2.
\]
For $0<|x|<1/2$ the last four factors have arithmetic mean one and
product strictly less than one.

\paragraph{All regular graphons.}
Let $W$ be an arbitrary graphon of constant degree $p$, and let
$r_W$ be its rooted triangle density. Integrating the pendant path
and then both triangles gives
\[
 t(B,W)=p^3\int r_W(x)^2\,dx\ge p^3t(C_3,W)^2.
\]
The complement is regular as well. After squaring, the bound for
$B\sqcup B$ follows from commonness of $4C_3\sqcup 6K_2$,
proved by Lee and Noel \cite[Theorem~3]{LeeNoel}.

\paragraph{All sufficiently cut-small perturbations.}
Use normalized kernels $G_\pm=1\pm U$, where $|U|\le1$,
and consider $\|U\|_\square\to0$. Write $J$ for the constant-one
kernel, $D=U\mathbf1$, $a=\int D$, and $d=\int D^2$. As usual
we identify a kernel with its integral operator. Define
\[
 r(x)=\int U(x,y)U(y,z)U(z,x)\,dy\,dz,\qquad
 \tau=\int r,\qquad E=d+\|r\|_2^2.
\]
Then $E\to0$. Indeed, $\|U\|_{\mathrm{op}}\le
t(C_4,U)^{1/4}\to0$, and $\|r\|_2^2\le t(C_4,U)$ by
Cauchy--Schwarz and $|U|\le1$.

For a symmetric kernel $G$ let
$R_G(x,y)=G(x,y)(G^2)(x,y)$, where $G^2$ is operator composition.
The two variables are the entry and exit vertices of a triangle;
the third vertex has been integrated. Consequently
\[
 t(B,G)=\langle\mathbf1,R_G^2G^3\mathbf1\rangle.
\]
This is the integral of a five-edge path with two successive
$R_G$-edges and three successive $G$-edges. Put
$T_\pm=R_{G_\pm}-J$. Both $T_\pm$ have operator norm tending to zero.
To verify this, put $S(x,y)=D(x)+D(y)$ and denote pointwise products
of kernels by $\odot$. Expansion gives
\[
 T_\pm= U^2+ U\odot S
          \ \pm\bigl(U+S+U\odot U^2\bigr).
\]
The terms involving $S$ have Hilbert--Schmidt norm at most $2\sqrt d$.
Both $U^2$ and $U\odot U^2$ have Hilbert--Schmidt norm at most
$t(C_4,U)^{1/2}$. The remaining term is $U$ itself.
The row integrals of $T_\pm$ and $G_\pm-J$ are, respectively,
\[
 e\pm o,\quad \pm D,\qquad
 e=D^2+2UD,\quad o=a+2D+r.
\]
Here $D^2$ is the pointwise square of the function $D$.
In particular $\int e=3d$, $\int o=3a+\tau$, and all these
row integrals have $L^2$ norm $O(\sqrt E)$, using $|D|\le1$.

Expand the two disjoint decorated paths around $J$ and average
over the signs. Each unselected edge contributes the constant one.
Selected edges therefore factor over their maximal consecutive runs.
A run of length one is $O(\sqrt E)$, and a run of length two is
$O(E)$ by Cauchy--Schwarz on its two row integrals. A run of length
at least three is $o(E)$: its two end row integrals have norm
$O(\sqrt E)$ and every intervening operator has norm $o(1)$.
It follows that all contributions selecting at least three edges
sum to $o(E)$. The assertion is exact when $E=0$, since then all
row integrals vanish.

There are four $R_G$-edges and six $G$-edges in the two paths.
Their adjacent pairs of types $R_GR_G$, $R_GG$ and $GG$ number
$2,2,4$, and their disjoint pairs number $4,22,11$.
Thus, writing
$M=\tfrac12(t(B,G_+)^2+t(B,G_-)^2)$ and $u=3a+\tau$, the
one- and two-edge contributions give
\[
 M-1=16d+2\|e\|_2^2+2\|o\|_2^2+2\langle o,D\rangle
                  +4u^2+22au+11a^2+o(E).
\]
We used $(\int e)^2=9d^2=o(E)$. On substituting $o=a+2D+r$,
this becomes
\begin{align*}
 M-1={}& 28\operatorname{Var}(D)+10\operatorname{Cov}(D,r)
          +2\operatorname{Var}(r)\\
 &+153a^2+60a\tau+6\tau^2+2\|e\|_2^2+o(E).
\end{align*}
The two quadratic forms, on the centered functions and on their
means, are both positive definite. Four times their determinants
are $4\cdot28\cdot2-10^2=124$ and
$4\cdot153\cdot6-60^2=72$. Together they dominate a positive
constant times $E$. This proves cut-local commonness of $B\sqcup B$.

\section{A three-class incidence witness}\label{sec:incwitness}
Let the odd girth of $H$ be $g$, and suppose there is no even cycle shorter than $2g$. Write $A=\sum_v\binom{d_v}{2}$, let $k_v$ count $g$-cycles through $v$, and set $I=\sum_vk_v(d_v-2)$ and $J=\sum_v\binom{k_v}{2}$. If $I^2>4AJ$, then both colour densities can be made strictly less than random, arbitrarily close to random in the uniform norm.
On three classes of weights $(1,1,Q)/(Q+2)$ take
\[
 B=\begin{pmatrix}1&0&-1/Q\\0&-1&1/Q\\-1/Q&1/Q&0\end{pmatrix}.
\]
It has zero degree and its nonzero operator eigenvalues are $\pm\lambda$ with $\lambda^2=1/(Q(Q+2))$. Its rooted $g$-cycle function is $\tau=\lambda^{g-1}(1,-1,0)$; its $2g$-cycle density is $\|\tau\|_2^2/Q$. Use $U=zB-az^g(\tau(x)+\tau(y))$, where $a=I/(2A)$. Swapping the first two classes negates $U$. Every term with a connected component of odd edge size vanishes. A pure $B$ term vanishes at a leaf. Up to $2g$ edges an even-sized nonvanishing connected pure selection is a $2g$-cycle or two $g$-cycles meeting at one vertex. To see this, a noncycle block contains a theta and hence a shorter even cycle. In a cactus with minimum degree two and a bridge there are at least two terminal cycles and a bridge, already more than $2g$ edges. The products of two separate $g$-cycle terms vanish by zero mean.
For one degree-correction edge and at most $g$ ordinary edges, expand the correction as a sum of one-root functions. After deleting that edge every ordinary leaf except possibly the marked root gives zero. A nonempty such component must contain a cycle, hence has at least $g$ edges. At equality this is just a $g$-cycle through the marked root; the unused edge is pendant (a chord would give a shorter cycle). Two degree-correction edges at this order can only contribute as an adjacent pair. Thus the coefficient of $z^{2g}$, divided by $\|\tau\|_2^2$, is
\[
 Aa^2-Ia+J+\#C_{2g}(H)/Q .
\]
All lower nonconstant coefficients vanish. Choose $Q$ sufficiently large to make this expression negative and then choose $z>0$ sufficiently small. This finite calculation is the incidence argument from the small-graph working draft and applies to every disjoint power by multiplication of the two equal densities.

\paragraph{Exact arithmetic supplement.} Run \texttt{python3 verify\_bouquet.py}. The script enumerates the degree and rooted triangle density of each cell in the four-cell colouring of the 24-vertex example. It checks the strict global witness and the arithmetic in the cut-local test.

\paragraph{AI declaration.}
The proposed mathematics and draft proofs were generated with Astra 6.2 Ultra from questions and follow-up directions by Jonathan Noel. AI also assisted in assembling the manuscript and checking the references. This is a draft for a team to check, explain and revise. No independent verification by Jonathan Noel or other proposed team members is claimed.

\end{document}